\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.90in]{geometry}
\usepackage{xcolor,etoolbox}
\makeatletter
\patchcmd{\@maketitle}{\topskip42\p@}{\topskip26\p@}{}{}
\patchcmd{\@maketitle}{\dimen@34\p@}{\dimen@23\p@}{}{}
\makeatother
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Two Errors in Erd\H{o}s and Howorka\textquoteright s Proofs in Extremal Graph Theory},pdfauthor={C. M. Hong},pdfstartview=FitH,pdfkeywords={Extremal graph theory, distance-critical graphs, determining pairs, twin vertices, Lean}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\EH}{Erd\H{o}s and Howorka}
\newcommand{\NN}{N_H}
\title[Two Errors in Erd\H{o}s and Howorka\textquoteright s Proofs]{Two Errors in Erd\H{o}s and Howorka\textquoteright s Proofs\\in Extremal Graph Theory}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{28 December 2026\quad\textnormal{DOI \href{https://doi.org/10.5281/zenodo.25729196}{10.5281/zenodo.25729196}}}
\edef\zipfile{\detokenize{Two Errors in Erdős and Howorka's Proofs in Extremal Graph Theory.zip}}
\IfFileExists{\zipfile}{}{\edef\zipfile{\detokenize{Two Errors in Erdős and Howorka’s Proofs in Extremal Graph Theory.zip}}}
\IfFileExists{\zipfile}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{\zipfile} >>} file {\zipfile}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F (Two Errors in Erdos and Howorka's Proofs in Extremal Graph Theory.zip) /UF <FEFF00540077006F0020004500720072006F0072007300200069006E00200045007200640151007300200061006E006400200048006F0077006F0072006B006100270073002000500072006F006F0066007300200069006E002000450078007400720065006D0061006C0020004700720061007000680020005400680065006F00720079002E007A00690070> /Desc (Lean sources, verification log and manuscript) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [<FEFF00540077006F0020004500720072006F0072007300200069006E00200045007200640151007300200061006E006400200048006F0077006F0072006B006100270073002000500072006F006F0066007300200069006E002000450078007400720065006D0061006C0020004700720061007000680020005400680065006F00720079002E007A00690070> \effile\space 0 R] >> }%
  \newcommand{\leanarchive}{The ZIP is also embedded in the PDF.}%
}{\newcommand{\leanarchive}{The Lean archive is a separate ZIP file.}}
\begin{document}
\begin{abstract}
In 1980, \EH{} claimed that each vertex in their construction is the unique common neighbor of its assigned $r$-set whenever the base graph is triangle-free, $r$-regular and of the prescribed size. We disprove this claim. Two disjoint squares yield a graph on 24 vertices in which none of the eight original vertices has a determining pair. Disjoint copies of $K_{r,r}$ give arbitrarily large failures at the prescribed size. The assigned sets work exactly when distinct base vertices have distinct open neighborhoods. For a base of order $m>r^2-2r+4$, no base vertex with a twin has an independent witness of size $r$ in the full construction. At equality for $r=4$, we give a 12-vertex base for which every failed assignment can be replaced. In a separate induction, \EH{} claimed that deleting a shared vertex from the assigned sets preserves uniqueness in the ambient graph. We disprove this step with arbitrarily large examples in which every reduced set fails. Both intended extremal bounds survive. Lean~4 verifies the counterexamples, the repaired induction and both asymptotic bounds.
\end{abstract}
\maketitle
\raggedbottom
\setlength{\abovedisplayskip}{7pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}

\section{Two squares}
In a finite simple graph $G$, write $N_G(v)$ for the open neighborhood of $v$. A set $W$ is a \emph{witness} for $x$ if
\[
                     \bigcap_{w\in W} N_G(w)=\{x\}.
\]
An independent witness of size two is a determining pair. By \cite[Theorem~1]{EH} and \cite[Proposition~2 and Corollary~4]{CT}, a graph is distance-critical precisely when each vertex has such a pair. This means that deleting any vertex increases the distance between two remaining vertices.

Let $f_1(r,n)$ be the minimum number of missing edges in a graph with $n$ designated vertices admitting $r$-element witnesses. The graph may have more vertices and a witness may contain edges. For $f_2(r,n)$ the graph has exactly $n$ vertices and each must have an independent witness. For fixed $r\ge2$ the intended bounds of \cite[Theorems~2 and~3]{EH} are, for some $c_r>0$,
\[
 (c_r+o(1))n^{1+1/r}\le f_1(r,n)\le f_2(r,n)
 \le \bigl((r!)^{1/r}+o(1)\bigr)n^{1+1/r}.
\]
In the proof of \cite[Theorem~3, p.~251]{EH} the authors take a triangle-free $r$-regular graph $H$ of order $m\sim(r!n)^{1/r}$. Keep its edges and label each old vertex $x$ by $\NN(x)$. Add one vertex for each independent $r$-set of old vertices that is not already a label. Make the new vertices a clique and give each exactly its label as old neighbors. Writing $M$ for this assignment, they conclude, ``Then $G$ and $M=M_0\cup M_1$ satisfy the conditions stated above.'' In particular, each label must witness its owner.

Take $H=C_4\sqcup C_4$. The four diagonals are already labels. The sixteen pairs meeting both squares supply sixteen new vertices. Fix an old vertex $x$ with neighbors $a,b$ in its square. The only possible old pair is $\{a,b\}$, also seen by the opposite corner. Could another pair work?

Two new vertices are adjacent. A mixed pair must consist of, say, $a$ and a new neighbor $t$ of $x$. Each of the four new vertices labeled by $a$ and a vertex of the other square sees both $a$ and $t$. Indeed, none is $t$, whose label contains $x$. Thus no old vertex has a determining pair.

The authors' cycles $C_k$ avoid this defect for $k\ge5$ since the neighbor pairs are distinct. Section~2 gives counterexamples at the prescribed scale.

\newpage
\section{Which witnesses can be replaced?}
Call two distinct vertices of $H$ \emph{twins} if their open neighborhoods in $H$ coincide. This comparison takes place before adding the clique. Allow at most $s$ of the eligible new labels to be omitted, and let $L(v)$ be the label of a vertex that remains. The full construction has $s=0$.

\begin{theorem}\label{main}
For $r\ge2$, the prescribed labels work at every vertex if and only if $H$ has no twins. An old vertex $x$ with a twin has no independent witness of size $r$ whenever
\[
                         \boxed{m>r^2-2r+4+s.}                     \tag{1}
\]
Under (1) the vertices without such witnesses are exactly the old vertices with twins. For $r=2$, every vertex has a determining pair if and only if $H$ has no twins, with no condition on $m$ or $s$.
\end{theorem}
\begin{proof}
The old neighbors of $v$ are exactly $L(v)$, a set of size $r$. Thus $y$ sees every member of $L(v)$ precisely when $L(y)=L(v)$. The new labels occur once each. All labels are independent, by triangle-freeness for the old labels and by construction for the new ones.

Let $\NN(x)=\NN(x')$ with $x\ne x'$. A witness of $r$ old vertices would equal $\NN(x)$. An independent witness contains at most one new vertex. Hence any replacement has the form
\[
                A\cup\{t\},\qquad A\subset\NN(x),\quad |A|=r-1,
\]
where $t$ is new and $x\in L(t)$. No retained new label can contain $A$. Indeed, its owner would differ from $t$ by independence, and would see the entire witness.

Put $C=\bigcap_{a\in A}\NN(a)$ and $d=|C|$. Then $2\le d\le r$ since $x,x'\in C$ and $A$ is nonempty. The set
\[
                 B=A\cup C\cup\bigcup_{a\in A}(\NN(a)\setminus C)
\]
has size at most $(r-1)+d+(r-1)(r-d)$. Each $z\notin B$ gives a distinct independent extension $A\cup\{z\}$. An extension that is an old label has its owner in $C$. There are at most $d-1$ distinct such labels, since $x,x'$ have the same label. Every other extension must be omitted. Consequently
\begin{align*}
 m &\le (r-1)+d+(r-1)(r-d)+(d-1)+s\\
   &=r^2-2+(3-r)d+s\le r^2-2r+4+s.
\end{align*}
The last inequality uses $d\ge2$ for $r\ge3$ and $d=2$ for $r=2$.

For the unconditional assertion about pairs, suppose every vertex has a determining pair. If $x,x'$ are twins, the preceding argument gives $A=\{a\}$ with $a$ in no retained new label. Write $\NN(x)=\{a,b\}$. Regularity gives $\NN(a)=\NN(b)=\{x,x'\}$. Hence $a$ also needs a replacement, which requires a retained new label containing $a$. This is impossible.
\end{proof}
\noindent\textbf{The size condition.}
For each fixed $r\ge2$, take arbitrarily many disjoint copies of $K_{r,r}$. Every old vertex has a twin and hence fails in the full construction once (1) holds. These examples satisfy the original size requirement even when $n$ is the \emph{actual} order of the expansion.

Indeed, let $I_j$ count independent $j$-sets of the base. There are at most $m$ distinct old labels, so $I_r\le n\le I_r+m$. For $j<r$ each independent $j$-set excludes at most $j(r+1)\le r^2-1$ vertices from extension. Counting extensions as in Section~5 and using $I_r\le\binom mr$ gives, for $m\ge r^2-1$,
\[
 (m-r^2+1)^r\le r!\,n\le m^r+r!\,m.
\]
Dividing by $m^r$ squeezes $r!n/m^r$ between $(1-(r^2-1)/m)^r$ and $1+r!/m^{r-1}$. Both tend to one, so $m\sim(r!n)^{1/r}$. 

\noindent\textbf{A misprint on page 251.}
Theorem~3 of \cite{EH} prints $(r!)^{1/4}$ and $n^{1+1/4}$. For $r=2,3$ this would contradict Theorem~2 since $1/r>1/4$. The base size in the proof and the conjectured limits on the same page both indicate $1/r$ in place of $1/4$.

\newpage
\section{Equality can rescue every twin}
\begin{proposition}\label{sharp}
There is a triangle-free $4$-regular base on $12=4^2-2\cdot4+4$ vertices with eight vertices in twin pairs, whose full expansion has an independent four-element witness at every vertex.
\end{proposition}
\begin{proof}
The first table specifies $H$ by listing the open neighborhood shared by the vertices in each row. The second gives a replacement $A\cup\{t\}$ for each vertex $x$ in a twin pair. The vertex $t$ is new and its label is $\{x\}\cup D$.
\begin{center}
\small
\begin{tabular}[t]{ll}
\toprule
$x$ & $\NN(x)$\\
\midrule
$0,1$ & $2,3,4,5$\\
$2$ & $0,1,6,7$\\
$3$ & $0,1,9,10$\\
$4,5$ & $0,1,8,11$\\
$6,7$ & $2,9,10,11$\\
$8$ & $4,5,9,10$\\
$9,10$ & $3,6,7,8$\\
$11$ & $4,5,6,7$\\
\bottomrule
\end{tabular}
\hspace{1.5em}
\begin{tabular}[t]{lll}
\toprule
$x$ & $A$ & $D$\\
\midrule
$0,1$ & $2,3,4$ & $6,7,8$\\
$4,5$ & $0,8,11$ & $2,9,10$\\
$6,7$ & $2,9,11$ & $0,1,8$\\
$9,10$ & $3,6,8$ & $0,1,11$\\
\bottomrule
\end{tabular}
\end{center}
The adjacency table is symmetric with independent rows of size four. In each replacement row, $\{x\}\cup D$ is independent, disjoint from $A$, and absent from the neighborhood table. Of the old vertices seeing $A$, only $x$ belongs to $\{x\}\cup D$. Every independent four-set containing $A$ already occurs in the first table. These tests exclude all other old vertices and all new vertices as common neighbors.

For example, the only old vertices seeing $2,3,4$ are $0,1$. Only $5$ extends that triple to an independent four-set, giving the repeated label of $0,1$. The new vertex labeled $\{0,6,7,8\}$ distinguishes $0$ from $1$. The other rows pass the same tests. Every vertex outside the four twin pairs keeps its prescribed witness.
\end{proof}
Thus even for the whole graph, the strict inequality in (1) cannot in general be weakened to a non-strict one. This proves sharpness at $r=4$ and $s=0$. For $r=3$ and $s=0$, equality would require a cubic graph on seven vertices, impossible since the degree sum would be odd.

\section{The induction step in the proof of Theorem 2}
Condition $(*)$ in \cite[pp.~249--250]{EH} assigns to each $x$ in a designated $n$-set $S$ an $r$-set $M(x)$ with unique common neighbor $x$ in the entire graph. In the induction step $r=k\ge2$, take a maximal $S_0\subseteq S$ whose labels are pairwise disjoint. The authors use Case~I for $|S_0|\ge n^{1/k}$ and Case~II for $|S_0|\le n^{1/k}$. The cases overlap at equality.

In Case~II the union $U$ of these labels has size at most $kn^{1/k}$. By maximality each $M(x)$ meets $U$. Assign $x$ to any $a\in M(x)\cap U$ and call the resulting group $S_a$. The authors discard groups smaller than the induction cutoff $N_{k-1}$. For each remaining group they assert that
\[
                         M_a(x)=M(x)\setminus\{a\},\qquad x\in S_a,
\]
satisfies $(*)$ at arity $k-1$. Restricting the domain of $M_a$ leaves the ambient test unchanged. A vertex outside $S_a$ can see all of $M_a(x)$ while missing $a$.

\newpage
\begin{proposition}\label{case}
For arbitrarily large instances of Case~II with $r=2$ and $S=V(G)$, every reduced label fails in the ambient graph. The largest assigned group can be forced to exceed any fixed cutoff, regardless of the assignment.
\end{proposition}
\begin{proof}
Use the full expansion of any twin-free triangle-free $2$-regular base on $m\ge7$ vertices. Every label works. The vertices correspond bijectively to independent pairs of the base. Each old vertex has $m-3$ possible partners, so $2n\ge m(m-3)$. A disjoint family of labels has size at most $m/2<\sqrt n$. Thus Case~II applies. There are at most $m$ groups, one of size at least $n/m\ge(m-3)/2$. Every reduced label consists of one old vertex with at least two old neighbors. It cannot be a witness. Take disjoint copies of $C_6$, equivalently $K_{3,3}$ with a perfect matching removed in each copy. The largest group eventually passes the induction cutoff.
\end{proof}

\noindent\textbf{The original induction survives.}
Require $x$ to be the unique common neighbor of $M(x)$ \emph{among vertices of $S$}. Labels still lie in the ambient graph. Schubr \cite[\S4.1, Lemma~4.2]{Schubr} already uses this comparison among designated vertices in a set-pair argument. We use it as the induction hypothesis on each current group.

For $t$ pairwise disjoint labels, every designated vertex outside their union and their owners misses an endpoint of each. These missing edges are distinct since just one end lies in the union. This gives at least $t(n-(k+1)t)$ missing edges incident with $S$. For $k=1$ the singleton labels are distinct, so take $t=\lfloor n/4\rfloor$. In Case~I take $t=\lfloor n^{1/k}\rfloor$.

In Case~II every member of $S_a$ sees $a$. Thus a rival in $S_a$ seeing the reduced label would see the original one. The discarded groups together contain at most $N_{k-1}kn^{1/k}=o(n)$ vertices. Induction gives at least $c_{k-1}^{\prime}|S_a|^{k/(k-1)}$ missing edges incident with each retained group, for some $c_{k-1}^{\prime}>0$. Put $p=k/(k-1)$. The retained groups have total size $u=n-o(n)$. Jensen's inequality gives $\sum_a |S_a|^p\ge u^p/(kn^{1/k})^{p-1}\sim k^{1-p}n^{1+1/k}$ since $p-(p-1)/k=1+1/k$. Each missing edge is counted at most twice. This proves the induction step.

\begin{proposition}\label{lower}
Let $|S|=n$ and suppose the $r$-element labels have local uniqueness on $S$, where $r\ge1$. Write $e_S$ for the number of missing unordered edges incident with $S$. For every integer $b\ge0$,
\[
                          2e_S\ \ge\ b\max\{0,n-(b+1)^r\}.           \tag{2}
\]
In particular, if $n\ge2\cdot2^r$, choose $b\ge1$ with $2(b+1)^r\le n<2(b+2)^r$. Then $4e_S\ge nb$.
\end{proposition}
\begin{proof}
Count a vertex itself among its nonneighbors. We first prove that a group with local uniqueness, labels of size $k$, and at most $b$ ambient nonneighbors per vertex has size at most $(b+1)^k$. For $k=0$ every vertex sees the empty set, so there is at most one. Otherwise choose a member $x$ of a nonempty group. Every other member $y$ has some $a\in M(y)$ missed by $x$ (possibly $a=x$). For each of at most $b$ choices of $a$, group all members whose labels contain it. Deleting $a$ gives local uniqueness there, so induction bounds the original size by
\[
                           1+b(b+1)^{k-1}\le(b+1)^k.
\]
Overlap between groups causes no difficulty in an upper bound.

Apply this to the designated vertices with at most $b$ nonneighbors. Each remaining vertex misses at least $b$ other vertices. Each missing unordered edge is counted at most twice, proving (2). The last assertion follows by taking the largest $b$ with $2(b+1)^r\le n$.
\end{proof}
Since $b+1\le(n/2)^{1/r}<b+2$, we may take $c_r=2^{-1/r}/4$ in Section~1. Schubr \cite[Theorem~4.1]{Schubr} proves this order of growth by a different method, with stronger constants.
\newpage
\section{Repair at every sufficiently large order}
\begin{proposition}\label{upper}
Fix $r\ge2$, set $c=2(r+1)^2$ and suppose $n\ge4r!+2c+4$. Put $t=\lceil(r!n)^{1/r}\rceil$. There is a graph $G$ on exactly $n$ vertices with an independent witness of size $r$ at every vertex and
\[
                         \binom{n}{2}-|E(G)|\le n(t+c).                \tag{3}
\]
\end{proposition}
\begin{proof}
Take $q=\lfloor t/(2(r+1))\rfloor+r+1$ disjoint copies of $K_{r+1,r+1}$ with a perfect matching removed in each. The omitted partner distinguishes vertices on the same side of a copy. Neighborhoods on opposite sides or in different copies are disjoint and nonempty. The base is therefore twin-free, triangle-free and $r$-regular. Its order $m=2q(r+1)$ satisfies
\[
                      t+(r-1)(r+1)\le m\le t+c\le n.
\]
For the last inequality, $n-c\ge n/2$ gives $(n-c)^r\ge(n-c)^2\ge r!n$.

Let $I_k$ count independent $k$-sets in the base. At most $k(r+1)$ vertices lie in such a set or have a neighbor in it. Counting extensions for $0\le k<r$ gives
\[
                 (k+1)I_{k+1}\ge I_k\bigl(m-k(r+1)\bigr)\ge tI_k.
\]
Since $I_0=1$, we have $r!I_r\ge t^r\ge r!n$. Exactly $m$ labels are used by old vertices. Retain any $n-m$ of the remaining labels. Theorem~\ref{main} gives the witnesses. Every missing edge has an old endpoint, so there are at most $mn$ of them.
\end{proof}
Since $t<(r!n)^{1/r}+1$, (3) gives $f_2(r,n)/n^{1+1/r}\le(r!)^{1/r}+(1+c)n^{-1/r}$.

\noindent\textbf{Scope.}
Steane \cite[after Theorem~4.8]{Steane} showed that the separate prediction of exact optimality for cycles \cite[p.~251]{EH} fails at nine vertices. Schubr \cite{Schubr} gives infinitely many improvements.

\noindent\textbf{Formal verification.}
Lean and Mathlib 4.37.1. The proofs, build log and index accompany this paper at \href{https://doi.org/10.5281/zenodo.25729196}{doi:10.5281/zenodo.25729196}. \leanarchive{} All names below are in \texttt{EH}.
\begin{center}
\footnotesize
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declarations\\
\midrule
Two squares and scale & \texttt{Squares.counterexample}, \texttt{prescribedSize}, \texttt{scaledFailures}\\
Theorem~\ref{main} & \texttt{Expansion.criterion}, \texttt{Expansion.robust}, \texttt{Expansion.pairs}\\
Proposition~\ref{sharp} & \texttt{Sharp.table}, \texttt{Sharp.sharp}\\
Proposition~\ref{case} & \texttt{Expansion.caseII}, \texttt{arbitrarilyLarge}\\
Induction & \texttt{jensen}, \texttt{retainedLimit}, \texttt{originalInduction}\\
Proposition~\ref{lower} & \texttt{localEstimate}, \texttt{lowerEdges}, \texttt{lowerOrder}\\
Proposition~\ref{upper} & \texttt{exactOrder}, \texttt{upperOrder}\\
Asymptotic bounds & \texttt{extremalBounds}, \texttt{fourthRootImpossible}\\
\bottomrule
\end{tabular}
\end{center}
Lean checks 84 theorems. The distance characterization is cited from \cite{EH,CT}.

\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\end{document}